\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,mathtools,microtype,xcolor,fancyhdr}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Deletion robustness on equally spaced moment curves: The cost of prescribing the empirical mean},pdfauthor={Etsuo Kato}}
\definecolor{navy}{HTML}{143452}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\shorttitle}{Equally spaced moment samples}
\author{Etsuo Kato}
\date{28 December 2026}

\newcommand{\ones}{\mathord{\hbox{\bfseries 1}}}
\newcommand{\opt}{n_{\rm opt}}
\newcommand{\uni}{n_{\rm av}}
\newcommand{\free}{n_{\rm free}}
\title{\color{navy}Deletion robustness on equally spaced\\moment curves\\[4pt]\large The cost of prescribing the empirical mean}
\begin{document}
\maketitle
\begin{abstract}
After any $r$ deletions from an equally spaced sample, we require a common target to remain interior to the convex hull of the surviving moment vectors of degrees one through $m$. Optimizing the target requires $\Theta(mr)$ sites. Prescribing the original empirical mean requires $\Theta(m^2r)$, with absolute constants even for one deletion. A projection formula constructs positive weights by solving a system of size at most $r$. A comparison of Hahn and Laguerre difference operators gives a finite lower bound and determines the joint lower limit of the empirical cost divided by $m^2r$. We also compare finite and continuous depth, derive exact quadratic and cubic tests with or without boundary targets, and determine the rounding limit sets in these degrees. The cubic grid matches the strict free-site minimum exactly for one through twelve deletions. We characterize the quadratic cost of requiring strictly positive weights by two square tests.
\end{abstract}

\section{Three choices of design}\label{sec:design}
Let $m,r\ge1$ be integers and $\gamma(x)=(x,\ldots,x^m)$. Use the grid
$G_n=\{(2j+1-n)/n:0\le j<n\}$. A target $\mu\in\R^m$ is robust if it belongs to the ordinary interior of the convex hull of the remaining vectors after every deletion of at most $r$ sites. This is equivalent to full affine span and a representation with strictly positive weights on every survivor: subtract a small fraction of the centroid for necessity, and use a supporting hyperplane for sufficiency. Affine changes of the variable induce invertible affine changes of moments, so the grid convention is immaterial.

Write $\opt$ for the least feasible $n$ with a freely chosen target, and $\uni$ for the least $n$ with target $\bar\mu_n=n^{-1}\sum_{x\in G_n}\gamma(x)$ computed \emph{before} deletion. Both depend on $m,r$. With unrestricted sites the minimum $\free$ is $(k+1)(r+1)$ in degree $2k-1$ and one more in degree $2k$ \cite[Theorem 1.1]{B}. Thus
$\free\le\opt\le\uni$. The grid here is uniform in the real variable, unlike the angular grids of \cite{B}.
\begin{theorem}\label{order}
Uniformly in $m,r\ge1$,
\[
 (m/2+1)(r+1)\le\opt\le(m+1)(r+1),\qquad
 1+\frac{m^2(2r+1)}{12}<\uni\le2r(m+1)^2.
\]
In particular $\opt=\Theta(mr)$ and $\uni=\Theta(m^2r)$. The cost ratio $\uni/\opt$ has order $m$.
\end{theorem}
The continuous maximum depth of \cite{A} describes the fixed-degree limit for $\opt$. Its discretization alone does not control the empirical mean when $r$ is small. We give direct finite estimates for that case.

\paragraph{Related work.}
Bernstein's quadratic scale for equal-weight integration (see \cite{GP}) concerns movable nodes. Wilson \cite{W} studies equidistant quadrature. Here the reference functional itself varies with the grid and surviving weights can change after each deletion. The issue is uniformity in the deletion budget, including a single missing site. Arestov and Raevskaya \cite{AR} solve the continuous sign problem at the uniform mean. We use their sharp constant in Section~\ref{sec:continuous}. The endpoint test is related to the last-sign-change problem in \cite[Theorem 3]{I}. Barnard et al.\ \cite{Gram} analyze Gram polynomials on the same midpoint grid via the Kummer function. For further discrete Chebyshev asymptotics see \cite{PW,PW2}. 

Area et al.\ \cite{Area} study zeros of discrete orthogonal polynomials. Peixoto \cite[Theorems 5.1--5.3]{Peixoto} establishes monotonicity and bounds for Gram zeros and bounds for symmetric Hahn zeros. His Gram bound yields an alternative proof of the joint lower estimate in Corollary~\ref{joint} when combined with our deletion test. Theorem~\ref{lag} compares operators on the first $r$ sites, treating both the symmetric and the asymmetric weights and giving a finite bound in terms of a degree-$r$ Laguerre zero.

 The finite tests in Sections~\ref{sec:low}--\ref{sec:rounding} do not require the continuous sign theorem of \cite{AR}. Section~\ref{sec:continuous} identifies the limiting slopes used in Section~\ref{sec:rounding}. No monotonicity in the grid size is assumed.

\section{Counting signs}\label{sec:projection}
For a polynomial $p=a_0+\sum_{i=1}^m a_i x^i$, put $L_\mu(p)=a_0+\sum a_i\mu_i$. By separation the minimum number of sites with $p(x)>0$, over nonzero $p$ with $L_\mu(p)=0$, must be at least $r+1$, and this suffices. Indeed an empty open side after deletion is exactly a separating or supporting hyperplane. Sites on the hyperplane do not count.

\begin{lemma}\label{sizes}
One has $m+2r+1\le\opt\le(m+1)(r+1)$, and $\opt(m,1)=m+3$.
\end{lemma}
\begin{proof}
Pass a hyperplane through the target and $m-1$ sites. Both sides need $r+1$ sites. For the upper bound any $m+1$ deletions of sets of size at most $r$ leave at least $m+1$ common sites at the stated size. These span a simplex by Vandermonde independence. Apply Helly's theorem \cite{Helly} to the interiors of the surviving hulls.

For one deletion take $n=m+3$. Let $g_j\in\R^2$ be the rows of a matrix whose columns are a basis of the kernel of the matrix with columns $(1,\gamma(x_j))$. Any two rows are independent: otherwise a nonzero kernel vector would be supported on at most $m+1$ sites. Put $w_j=\|g_j\|$. To delete $i$ replace $w_j$ by
$w_j-g_j\cdot g_i/\|g_i\|$. Only $i$ becomes zero; all other entries stay strictly positive. The change lies in the kernel. Divide by the unchanged total mass, using the original weights for the empty deletion.
\end{proof}

\begin{lemma}[Projection on the grid]\label{proj}
Index sites by $0,\ldots,n-1$ and let $K$ be the Euclidean orthogonal projection onto polynomial values of degree at most $m$. If $n-1\ge m(m+1)$, then
\[
 \max_{i,j}|K_{ij}|=K_{00}=\kappa
 =1-\prod_{h=0}^{m}\frac{n-1-h}{n+h}<\frac{(m+1)^2}{n}.
\]
\end{lemma}
\begin{proof}
For counting measure the reciprocal of $K_{ii}$ is the Christoffel function for degrees through $m$. Thus a maximum diagonal entry at an endpoint corresponds to an endpoint minimum of the Christoffel function, a problem studied by Dette \cite{Dette}. We use a direct grid argument here.

For each degree $1\le h\le m$, Zaremba's endpoint bound \cite{Z} applies since $h(h+1)\le n-1$. Thus each member of a degree-ordered orthonormal polynomial basis has maximum absolute value at the endpoint zero, including the constant. Summing squares bounds every diagonal entry by $K_{00}$. Cauchy--Schwarz bounds all entries.

For the exact value let $d=m+1$, $v(t)=(1,t,\ldots,t^m)^{\top}$ and
\[
 G(n)=\sum_{i=0}^{n-1}v(i)v(i)^{\top},\qquad \Delta(n)=\det G(n).
\]
The determinant lemma and $K_{00}=v(0)^{\top}G(n)^{-1}v(0)$ give $1-K_{00}=\Delta(n-1)/\Delta(n)$: removing zero leaves a translate of the shorter grid, with triangular basis change of determinant one.

The power sums extend polynomially in $n$, and expansion gives $\deg\Delta\le d^2$ since entry $(i,j)$ has degree $i+j+1$ for zero-based indices. At $n=t$ with $|t|<d$ integral the rank is at most $|t|$: for $t<0$ the recurrence for $G$ gives $G(t)=-\sum_{i=t}^{-1}v(i)v(i)^{\top}$. By constant row operations at least $d-|t|$ rows vanish at $t$, so the determinant has at least this multiplicity. The multiplicities total $d^2$ and $\Delta(d)>0$. Hence
\[
 \Delta(n)=C\prod_{|t|<d}(n-t)^{d-|t|}.
\]
Taking the ratio gives the claimed product. Since $m\ge1$, one minus the product satisfies
\[
 \kappa\le\sum_{h=0}^m\frac{2h+1}{n+h}<\frac{d^2}{n}.
\]
\end{proof}

\begin{prop}[Positive weights after deletion]\label{weights}
Assume $n-1\ge m(m+1)$, $n-r\ge m+1$ and $r\kappa<1/2$, with $\kappa$ as in Lemma~\ref{proj}. Then the empirical mean is robust. In particular $n\ge2r(m+1)^2$ suffices.
\end{prop}
\begin{proof}
For a nonempty deletion set $S$ of size at most $r$, let $E$ embed its coordinates into $\R^n$ by filling other entries with zeros. Solve
\[
 (I-E^{\top}KE)a=\ones_S,\qquad
 w=\frac1n\bigl(\ones-(I-K)Ea\bigr),
\]
where $\ones_S$ and $\ones$ are the all-ones vectors of lengths $|S|$ and $n$. The maximum absolute row sum of $E^{\top}KE$ is at most $r\kappa$, so the Neumann series gives $\|a\|_\infty\le(1-r\kappa)^{-1}$. Thus $E^{\top}w=0$ and on survivors
\[
 |nw_j-1|\le\frac{r\kappa}{1-r\kappa}<1 .
\]
The correction is orthogonal to every polynomial vector, including constants, so $w$ preserves total mass and all required moments. The survivors span by Vandermonde independence. For no deletions keep the uniform weights. The stated sample size satisfies all three inequalities by Lemma~\ref{proj}.
\end{proof}

\paragraph{Fixed-budget upper bound.}
For fixed $r$, if $n/m^2\to c>1$ as $m\to\infty$, then $\kappa\to1-e^{-1/c}$: expanding the logarithm of the product gives $-(m+1)^2/n+O(m^3/n^2)$. Taking $n=\lceil cm^2\rceil$ and decreasing $c$ to the threshold in Proposition~\ref{weights} gives
\[
 \limsup_{m\to\infty}\frac{\uni(m,r)}{m^2}
 \le \frac{1}{-\log(1-1/(2r))}.
\]

\section{A finite lower bound for the empirical mean}\label{sec:finite}
\paragraph{A finite necessary test.} Write $m=2k-1+b$, where $b\in\{0,1\}$.
On $G_n$ take $\omega=1$ in odd degree and $\omega=x-\min G_n$ in even degree. Let $P$ be monic of degree $k$ orthogonal for grid weights $\omega$, with largest root $\zeta$. For $n\ge m+2r+1$, the test $\omega P^2/(x-\zeta)$ is empirically centered by orthogonality. Hence at least $r+1$ sites must exceed $\zeta$. See Corollary~\ref{small} for sufficiency through degree three.

\begin{theorem}[A finite Laguerre lower bound]\label{lag}
Let $\ell_r$ be the first positive zero of the ordinary Laguerre polynomial of degree $r$. Then
\[
 \uni(m,r)>1+b+\frac{k(k+1+b)}{\ell_r},\qquad
 \uni(m,r)>1+\frac{m^2(2r+1)}{12}.
\]
In particular $\uni(m,1)\ge k(k+1+b)+2+b$.
\end{theorem}
\begin{proof}
Number the sites by $i$ from the right endpoint, starting at zero. With $\nu=n-1-b$ the positive weights of the preceding test on $0,\ldots,\nu$ are proportional to $\rho_i=1$ for $b=0$ and $\rho_i=\nu+1-i$ for $b=1$. In this coordinate normalize $P$ to a polynomial $q$ with $q(0)=1$. Robustness puts its smallest zero strictly beyond $r$, so $q(i)>0$ for $0\le i\le r$. We have $r<\nu$ by Lemma~\ref{sizes}.

Consider the Hahn difference operator of \cite[18.22.10--11]{DLMF} with parameters $(0,b,\nu)$, writing the negatives of its two shift coefficients as positive rates
\[
 (Au)_i=(i+1)(\nu-i)(u_i-u_{i+1})
       +i(\nu+1+b-i)(u_i-u_{i-1}),
\]
omitting terms with zero coefficient. Adjacent rates balance after multiplication by $\rho_i$, so $A$ is self-adjoint in the weighted inner product. Expansion on $i^j$ cancels degree $j+1$ and gives coefficient $j(j+1+b)$ in degree $j$. By orthogonality $Aq=\lambda q$ with $\lambda=k(k+1+b)$.

Restrict $A$ to $0,\ldots,r-1$ by setting the next entry to zero, obtaining $A_r$. For $u=(q(0),\ldots,q(r-1))$,
\[
 A_r u=\lambda u+r(\nu-r+1)q(r)e_{r-1}.
\]
Compare with the symmetric matrix
\[
 (Tv)_i=(i+1)(v_i-v_{i+1})+i(v_i-v_{i-1}),\qquad v_r=0 .
\]
Its quadratic form is $\sum_{i=0}^{r-1}(i+1)(v_i-v_{i+1})^2$. The leading principal determinants of $T-tI$ of sizes $j$ are $j!\mathcal L_j(t)$ by the Laguerre recurrence, with $\mathcal L_j(0)=1$. Hence the smallest eigenvalue is $\ell_r$. A minimizing unit vector $v$ may be taken nonnegative by the quadratic form, and the eigenvalue equation rules out zero entries. Summing that equation gives
\[
 (i+1)(v_i-v_{i+1})=\ell_r\sum_{j=0}^i v_j>0 .
\]
Thus, componentwise,
\[
 (A_rv)_i=(\nu-i)\ell_r v_i+i(1+b)(v_i-v_{i-1})\le \nu\ell_r v_i .
\]
Pairing against $u$ yields
\[
 \lambda\langle v,u\rangle_\rho
 <\langle v,A_ru\rangle_\rho
 =\langle A_rv,u\rangle_\rho
 \le \nu\ell_r\langle v,u\rangle_\rho .
\]
This proves the first bound. The trial vector $v_i=r-i$ gives $\ell_r\le3/(2r+1)$, proving the second. Finally $\ell_1=1$.
\end{proof}

\paragraph{Comparison with Peixoto's Gram bounds.}
Take $m=2k-1$, $k\ge2$, and suppose the empirical mean is robust on $G_n$. Write $g_k(n)$ for the largest zero of the degree-$k$ Gram polynomial on this grid and $x_k$ for the largest Legendre zero of the same degree. With degree $k$ and grid size $n>k$, Peixoto \cite[Theorem 5.2, (25)]{Peixoto} gives
\[
 x_k\sqrt{1-(k-1)^2/n^2}\le g_k(n)\le x_k\sqrt{1-1/n^2}.
\]
Here $g_k(n)=\zeta$. The $(r+1)$st site from the right must strictly exceed this zero. With $t=2r+1$, rationalizing the lower Gram bound therefore gives
\begin{equation}\label{gramtest}
 t<n(1-g_k(n))\le n(1-x_k)+
 \frac{x_k(k-1)^2}{n\bigl(1+\sqrt{1-(k-1)^2/n^2}\bigr)} .
\end{equation}
At $i=0$ the Hahn equation gives $q(1)=1-k(k+1)/(n-1)$. Since $r\ge1$, robustness forces $q(1)>0$, hence $n-1>k(k+1)$ independently of the Laguerre comparison.

For fixed $r$, take a subsequence on which $n/k^2\to a<\infty$. Then $a\ge1$. Write $J=j_{0,1}$ for the first positive zero of $J_0$ ($J\approx2.40483$). Since $k^2(1-x_k)\to J^2/2$ by the Legendre zero asymptotic \cite[after Theorem 3]{AR}, \eqref{gramtest} gives $2t\le J^2a+1/a$. The smaller root of $J^2a^2-2ta+1=0$ is $1/(t+\sqrt{t^2-J^2})<1$. Taking minimum counts and using $m^2/k^2\to4$ yields
\begin{equation}\label{gramconstant}
 \liminf_{m\to\infty}\frac{\uni(m,r)}{m^2}
 \ \ge\ C_r:=\frac{t+\sqrt{t^2-J^2}}{4J^2}.
\end{equation}
This also covers even degrees: dropping the last coordinate preserves interior membership in each projected hull, so $\uni(2k,r)\ge\uni(2k-1,r)$. Peixoto's symmetric Hahn estimate \cite[Theorem 5.3]{Peixoto} does not directly cover parameters $(0,1)$.

For $r=1,2,3$, respectively, the coefficients $C_r$ are approximately $0.20722$, $0.40565$, $0.58679$. Theorem~\ref{lag} gives the larger coefficients $1/(4\ell_r)$, approximately $0.25000$, $0.42678$, $0.60129$. These are lower bounds, not evaluations of the fixed-budget limits.

\begin{proof}[Proof of Theorem~\ref{order}]
Lemma~\ref{sizes} and Proposition~\ref{weights} give the upper bounds. Theorem~\ref{lag} gives the empirical lower bound. For the product lower bound, \cite[Theorem 1.1]{B} gives
\[
 \opt\ge\free\ge(m/2+1)(r+1).
\]

For completeness, the gap argument of \cite[Section 2]{B} gives this last inequality directly. Take $k=\lceil m/2\rceil$ and use positive representing weights on the undeleted grid. The monic degree-$k$ orthogonal polynomial $P$ has $k$ simple roots $z_1<\cdots<z_k$ inside the span of the sites. Otherwise the product of its interior sign-change factors has degree below $k$ and its product with $P$ has constant weak sign and nonzero sum against the weights. The tests
\[
 -P^2/(x-z_1),\quad -P^2/((x-z_i)(x-z_{i+1}))\ (1\le i<k),\quad P^2/(x-z_k)
\]
are centered by orthogonality and have degree at most $2k-1$. Their positive sets are the disjoint gaps cut out by the roots, so each gap needs $r+1$ sites.
\end{proof}

\section{Continuous depth and convergence of targets}\label{sec:continuous}
Let $D(\mu)$ be the minimum uniform probability of an open side through $\mu$ on $[-1,1]$, and $D_n(\mu)$ its empirical counterpart. Write $d_m=\max_\mu D(\mu)$, $\delta_n=n\max_\mu D_n(\mu)$. Put $b_m=\lfloor m/2\rfloor+1$. Each additional positive component costs at least two roots counted with multiplicity, including a double root for an isolated puncture. Thus there are at most $b_m$ intervals. Each count differs from $n$ times its uniform mass by at most one, by rescaling the midpoints to consecutive integers and rounding the two ends. Taking infima, then maxima, gives
\[
 \sup_\mu|nD_n(\mu)-nD(\mu)|\le b_m,\qquad |\delta_n-nd_m|\le b_m .
\]
In particular
\[
 \frac{r+1-b_m}{d_m}\le\opt\le\left\lceil\frac{r+1+b_m}{d_m}\right\rceil .
\]
No nesting of grids is needed. By the centerpoint theorem \cite{Rado} (hyperplanes have zero population mass), also \cite[Corollary 6.2]{A}, $d_m\ge1/(m+1)$, so $\opt=r/d_m+O(m^2)$ with an absolute constant.

For fixed $m$, all empirical maximizers for $n$ sufficiently large belong to the compact moment hull. The continuous side probability is jointly continuous in the target and unit normal by dominated convergence, since no nonzero normal produces a constant polynomial. Minimization on the sphere preserves continuity. Every limit of maximizers is therefore the unique deepest point of \cite[Theorem 1.1]{A}. The same argument applies to any robust targets at the minimum counts as $r\to\infty$, since their depths are at least $(r+1)/\opt$.

\begin{prop}[Prescribed mean]\label{meanlimit}
Let $\xi_m$ be the largest zero of $P_k^{(0,0)}$ for $m=2k-1$ and of $P_k^{(0,1)}$ for $m=2k$, in Jacobi notation. Then
\[
 \lim_{r\to\infty}\frac{\uni(m,r)}r=\frac2{1-\xi_m},
 \qquad
 \lim_{m\to\infty}\lim_{r\to\infty}\frac{\uni(m,r)}{m^2r}
 =j_{0,1}^{-2},
\]
where $j_{0,1}$ is the first positive zero of $J_0$.
\end{prop}
\begin{proof}
Theorem 3 and the immediately following asymptotic in \cite{AR} give the minimum nonnegative length $1-\xi_m=2j_{0,1}^2/m^2+O(m^{-3})$ at the uniform population mean. Roots have zero length. Divide by two for probability. For fixed $m$, midpoint convergence of $\bar\mu_n$, continuity and the uniform discrepancy estimate imply $D_n(\bar\mu_n)\to a=(1-\xi_m)/2$. On a tail this depth lies between $a\pm\epsilon$ for $0<\epsilon<a$. Thus for large $r$ the minimum lies between $(r+1)/(a+\epsilon)$ and $\lceil(r+1)/(a-\epsilon)\rceil$. Let $\epsilon$ decrease to zero.
\end{proof}
For example the coefficients for degrees two and three are $3$ and $3+\sqrt3$. This argument does not interchange the limits.

\begin{cor}[Fixed and growing deletion budgets]\label{joint}
For fixed $r$ and for unrestricted joint growth, respectively,
\[
 \liminf_{m\to\infty}\frac{\uni(m,r)}{m^2}\ge\frac1{4\ell_r},
 \qquad
 \liminf_{\min(m,r)\to\infty}\frac{\uni(m,r)}{m^2r}
 =j_{0,1}^{-2}.
\]
\end{cor}
\begin{proof}
The first assertion is immediate. The Laguerre Mehler--Heine formula \cite[Section 18.11(ii)]{DLMF} gives $\mathcal L_r(t/r)\to J_0(2\sqrt t)$ uniformly on bounded positive intervals including zero. Positivity before the first zero and a sign change there give $r\ell_r\to j_{0,1}^2/4$. Theorem~\ref{lag} therefore bounds the joint lower limit from below. For the reverse inequality, for each $m$ choose $r_m\ge m$ so that the normalized cost differs by less than $1/m$ from its fixed-degree limit in Proposition~\ref{meanlimit}. This diagonal sequence attains the stated limit. No joint upper limit is asserted.
\end{proof}

\paragraph{Alternative proof of the joint lower estimate.}
The finite inequality \eqref{gramtest}, derived from Peixoto's bound, avoids any need for uniformity in the fixed-$r$ bound \eqref{gramconstant}. For odd degree $2k-1$ the second term on the right of \eqref{gramtest} is less than $(k-1)^2/n<1$ by the one-step Hahn test. Hence $2r<n(1-x_k)$. By projection the same inequality holds for degree $2k$. In either case,
\[
 \frac{\uni(m,r)}{m^2r}>\frac{2}{m^2(1-x_k)}
 \longrightarrow \frac{1}{j_{0,1}^2}\qquad(k\to\infty).
\]
The right side is independent of $r$. This proves the lower estimate along every joint sequence. The same diagonal choice based on Proposition~\ref{meanlimit} supplies the reverse inequality for the lower limit.

\section{Exact finite tests in degrees two and three}\label{sec:low}
Put
\[
 s=r+1,\quad N=n-1,\quad H=N-2r,\qquad t_j=2j-N\quad(0\le j\le N).
\]
Use moments on this integer scale. In particular $M$ denotes the second moment, equal to $n^2$ times that on $G_n$. We also treat the \emph{closed} problem, requiring membership in every surviving hull and allowing zero weights. Its separation test counts $p\ge0$ instead of $p>0$. The size bounds below are consequences of the unrestricted minima in \cite[Theorem 1.1 and Proposition 3.2]{B}.
\[
\begin{array}{c|cc}
 &\text{strict}&\text{closed}\\\hline
 m=2 & n\ge 2s+1 & n\ge 2s\\
 m=3 & n\ge 3s & n\ge 3s-1
\end{array}
\]
Indeed even a closed robust target is interior to the original full-dimensional hull. Otherwise a supporting face has at most $m$ affinely independent sites and deleting a site of positive barycentric weight destroys representation. If $n\le m+1$ uniqueness already rules out robustness.

Reflection and convexity reduce existence to targets $(0,M)$ or $(0,M,0)$. Under the displayed bounds all survivor hulls are full dimensional. By Vandermonde independence their facets pass through exactly $m$ sites. Thus for a monic polynomial with $m$ distinct grid roots and at most $r$ positive sites we require negative expectation, and for at most $r$ negative sites positive expectation. These tests are necessary by deletion and sufficient by the facet description. In the closed case take weak inequalities throughout.

\begin{theorem}[Symmetric target intervals]\label{interval}
Under the corresponding size bounds the complete symmetric tests are $L_m<M<U_m$ in the strict problem and $L_m\le M\le U_m$ in the closed problem, where
\[
 L_2=s^2-((N-s)\bmod 2),\qquad U_2=NH,\qquad U_3=H^2,
\]
\[
 L_3=\max_{\substack{0<v<2s\\v\equiv N\pmod 2}}
 \frac{Nv(2s-v)}{H-2+2v}.
\]
For $L_3$ only the admissible neighbors bracketing
$(\sqrt{(H-2)^2+4s(H-2)}-(H-2))/2$ need be tested, using the nearest endpoint if outside.
\end{theorem}
\begin{proof}
For quadratic roots $a<b$ the expectation is $M+ab$. Deleting the inside requires $b-a\le2s$, so the largest $-ab$ occurs at gap $2s$ with midpoint closest to zero. Indeed a shorter gap gives at most $(s-1)^2$. Deleting the outside requires $b-a\ge N+H$. At a fixed gap $d$, $-ab$ is smallest with a root at an endpoint, giving $N(d-N)$, minimized at $d=N+H$.

For cubic roots $a<b<c$ reflection handles the reverse orientation. Deleting the positive sites gives exactly
\[
 c\ge H,\qquad b-a\le c-H+2,\qquad abc+(a+b+c)M>0
\]
with the last inequality weak in the closed case. We may take $M>0$ since zero would force all mass at zero even after deleting it. Here $H\ge s\ge2$.

If $a=-u<0<b=v$, then $u+v\le c-H+2$ and $c+v-u>0$. The lower cut $cuv/(c+v-u)$ increases with $u$. Substituting $u=c-H+2-v$ gives $cv(c-H+2-v)/(H-2+2v)$, increasing in $c$ on this range. The substitution preserves parity since $v\equiv H\equiv N\pmod2$. At $c=N$ we have $u=2s-v<N$, which realizes every cut in $L_3$ since $N\ge2s$. Differentiation gives the stated neighbor rule (for $H=2$ the function decreases).

If $a=-u<b=-v<0$, only $u+v>c$ imposes an upper cut. At $M=H^2$ the expression is
\[
 c(uv+H^2)-H^2(u+v).
\]
When $(u-H)(v-H)\ge0$, replacing $c$ by $H$ proves nonnegativity. Otherwise $v\le H-2$ by parity, hence $c\ge H+u-v-2\ge u$ and the expression is at least $v(u^2-H^2)$. For negative slope decreasing $M$ below $H^2$ makes the inequality strict. Equality with negative slope occurs at $(-H-2,-H,H)$ for every allowed $H$. If $b=0$, then $c+a\ge H-2$, and equality at zero slope is harmless in the closed case. The strict case has $H\ge s+1$. For $a\ge0$ there is no further restriction.
\end{proof}

\begin{cor}[Empirical mean]\label{meancount}
In degree two $\uni=3r+3$, and the closed minimum is $3r+2$. In degree three the minimum is $1+N$ for the first integer $N$ above
\[
 \frac{6r+1+\sqrt{12r^2+12r+1}}{2},
\]
allowing equality in the closed case.
\end{cor}
\begin{proof}
Insert $M=N(N+2)/3$. For degree two the upper test reduces to $N>3r+1$ and even at equality $M=3s^2-2s>s^2$. For degree three $N+2\ge3s$, so $v(2s-v)<s(H-2+2v)$ gives the lower test. The upper test is $N^2-(6r+1)N+6r^2>0$. At $N=3r+1$ this quadratic is negative, so only the larger root matters.
\end{proof}

\begin{cor}[Sufficiency in small degrees]\label{small}
Assume $n\ge m+2r+1$. For $m\le3$ the empirical mean is robust if and only if the grid has at least $r+1$ sites strictly above $\zeta$ from Section~\ref{sec:finite}.
\end{cor}
\begin{proof}
In integer coordinates the test reads $H>n\zeta$. In degree one the root is zero and both sides require $r+1$ sites. In degree two the mean for weights $t+N$ is $(N+2)/3$, so the test reads $N>3r+1$. In degree three the monic orthogonal polynomial is $t^2-N(N+2)/3$ by symmetry. As $H>0$, the test reduces to the upper inequality of Corollary~\ref{meancount}. The proof of Corollary~\ref{meancount} gives sufficiency at every size satisfying the strict size bounds of Section~\ref{sec:low}. In degree three the only remaining range is $2r+3\le N\le3r+1$. There $N^2-(6r+1)N+6r^2<0$ by convexity: the endpoint values are $-2r^2-8r+6$ and $-3r^2-3r$, respectively. Thus the root test also fails throughout this range.
\end{proof}

\section{Minimum counts, rounding and target location}\label{sec:rounding}
\begin{prop}[Quadratic minimum and boundary cases]
For degree two take the first $N$ with $NH>L_2$ (weak for closed). The minimum count is $N+1$. Equivalently test $\lfloor r+\sqrt{r^2+s^2}\rfloor$ and its successor, excluding sizes below the relevant bound. At $N=2s$ the strict test holds precisely for $s=2,3$. The strict minimum exceeds the closed one by one exactly when
\[
 2r(r+1)\quad\hbox{\normalfont or}\quad 2r(r+1)+1
\]
is a square. Otherwise they coincide.
\end{prop}
\begin{proof}
By Theorem~\ref{interval} the real crossing of $NH=s^2$ is at this radical and lowering the right side by one shifts the crossing by less than one. At $N=2s$ compare $4s$ with $s^2-(s\bmod 2)$. At the closed lower endpoint $N=2s-1$ feasibility is possible only for $s=2$, with equality. Since $NH-L_2$ increases strictly with $N$ on this range, a gap occurs precisely at equality, and the next integer passes strictly. Put $q=N-r$. Equality means
\[
 q^2=r^2+s^2-((q-1)\bmod 2).
\]
The two square tests give exactly the required parities and $q\ge r+1$. Both alternatives recur infinitely often by taking $2r+1+q\sqrt2=(1+\sqrt2)^j$ for integers $j\ge2$ and using norms $\pm1$.
\end{proof}

\begin{theorem}[Cubic minimum]\label{cubic}
Write $N=H+2s-2$ and set
\[
 F_s(H)=(Ns-H^2)^2-NH^2(H-2),\quad z=s-H^2/N,\quad
 \delta=\operatorname{dist}(z,N+2\mathbb Z).
\]
Let $h_s$ be the unique real zero of $F_s$ on $[s,\infty)$. To find the minimum take $H=\lfloor h_s\rfloor$. If the size bound holds and
\[
 F_s(H)<N^2\delta^2
\]
then use this $H$, otherwise increase it by one. Use $\le$ for the closed problem. In particular if $\lfloor h_s\rfloor=s$ the strict rule uses $s+1$. The answer is $n=H+2r+1$. In particular
\[
 \opt(3,r)=3r+3\quad\Longleftrightarrow\quad 1\le r\le12.
\]
The closed grid attains $3r+2$ only for $r=1$.
\end{theorem}
\begin{proof}
The lower cuts must fit below $H^2$. After multiplication this asks that
\[
 Q(v)=Nv(2s-v)-H^2(H-2+2v)=F_s(H)/N-N(v-z)^2
\]
be negative at all admissible $v$, or nonpositive for closed hulls. For $z>0$, $z<s$, so a nearest parity point is admissible unless it is zero. At zero $Q(0)\le0$, strictly for $H>2$, which suffices for the same decision. If $z\le0$, $F_s(H)<0$ since $F_s$ is decreasing and already negative where $z$ first vanishes ($z(s)>0$ and $H^2/N$ increases).

Indeed $F_s(s)-(3s-2)^2=(s-2)(s-1)(s^2+3s-2)\ge0$ and
\[
 F_s'(s)=-2s(7s^2-12s+4),\qquad
 F_s''(H)=-24(s-1)H-6s^2+16s-8<0 .
\]
Thus the root exists and is unique. For $s\ge3$, $-F_s'(s)>(3s-2)^2$ and $-F_s''(H)>2N$ on this ray. Hence $F_s(H)>N^2$ whenever $s\le H\le h_s-1$, by integrating $-F_s'(x)\ge-F_s'(H)>N(H)^2$ from $H$ to $h_s$, where $N(H)=H+2s-2$. Above the root every test passes. For $s=2$ the root lies between two and three and the closed test at two gives equality. This proves the rule and the closed assertion.

At the strict free count $H=s+1$,
\[
 F_s(s+1)=s(s^3-14s^2+9s+8),\quad
 F_s(s+1)-(3s-1)^2=(s^2-1)(s^2-14s+1).
\]
The first is negative for $2\le s\le13$ since $s(14-s)\ge13\ge9+8/s$ with no simultaneous equality. The second is positive for $s\ge14$. This proves the claimed cutoff. At $r=13$ the bounds are $7011/31<M<225$ for $n=42$ and $224<M<256$ for $n=43$.
\end{proof}

\begin{theorem}[Rounding limits]\label{round}
Let $\alpha>1$ solve $4\alpha^3+3\alpha^2-4\alpha-4=0$ and put
\[
 f(x)=-4x^3-3x^2+4x+4,\quad g(x)=4x^3+8x^2-4x-8.
\]
In degrees two and three respectively define
\[
 (a_2,c_2)=(1+\sqrt2,1+1/\sqrt2),\qquad
 (a_3,c_3)=(2+\alpha,1+\alpha-g(\alpha)/f'(\alpha)).
\]
Numerically $\alpha\approx1.0666$ and $c_3\approx2.1718$. Then $1/d_m=a_m$ and the limit set of $\opt(m,r)-a_m r$ is exactly $[c_m,c_m+1]$. The closed minimum has the same limit set.
\end{theorem}
\begin{proof}
In degree two the radical plus one is $a_2r+c_2+O(1/r)$ and the parity correction shifts the threshold by $O(1/r)$. In degree three
\[
 s^{-4}F_s(sx)=f(x)+g(x)/s+(4-4x^2)/s^2 .
\]
The simple root gives $h_s=\alpha s-g(\alpha)/f'(\alpha)+O(1/s)$ by the implicit function theorem. The bound on $-F_s'$ shows that any accepted integer below $h_s$ differs from it by $O(1/s)$ since $N=O(s)$ there. Thus in either degree the count lies between $a_mr+c_m-O(1/r)$ and $a_mr+c_m+1+O(1/r)$ and equals the ceiling of $a_mr+c_m$ away from an $O(1/r)$ neighborhood of integers. Section~\ref{sec:continuous} identifies the strict slope. Both slopes are irrational (the cubic has no rational root by the rational root test). Density of irrational rotations gives every interior limit point, and closedness gives the endpoints.
\end{proof}

\begin{prop}[All targets at the minimum]
In degrees two and three every robust target at the respective strict or closed minimum is within $O(1/r)$ of the continuous deepest point on the $G_n$ scale.
\end{prop}
\begin{proof}
Write $X,M,Y$ for the first three moments on the integer scale, omitting $Y$ in degree two. Reflection averaging leaves $M$ unchanged. In degree two $s^2-1\le M\le NH=s^2+O(s)$, and the outside tests with roots $-N,H$ and their reflections give $(N-H)|X|\le NH-M$. Hence $X=O(1)$.

In degree three $H=\alpha s+O(1)$. Choose an admissible nearest parity point $v$ to $z$, possible for large $s$ since $z/s\to1-\alpha^2/(2+\alpha)\in(0,1)$. Put $u=2s-v$. Since $|H-h_s|=O(1)$ and $F_s'=O(s^3)$ between them, $F_s(H)=O(s^3)$. Thus we have $Q(v)=O(s^2)$, hence $H^2-M=O(s)$ by the cut with roots $(-u,v,N)$, whose slope is $H-2+2v$. For any tested triple and its reflection,
\[
 |Y+(ab+ac+bc)X|\le abc+(a+b+c)M .
\]
For the lower triple just chosen and the upper triple $(-H-2,-H,H)$ both right sides are $O(s^2)$. The two coefficients of $X$ are $-uv-2H^2+O(s)$ and $-H^2$, separated by order $s^2$. Thus $X=O(1)$ and $Y=O(s^2)$. Dividing each moment by the corresponding power of $n$ yields the claimed rate to the same limit for both conventions. Section~\ref{sec:continuous} identifies that limit from the strict case.
\end{proof}

\begin{cor}
In either degree the strict and closed minima differ on a set of deletion budgets of natural density zero.
\end{cor}
\begin{proof}
By the rounding proof, disagreement requires $\operatorname{dist}(a_mr+c_m,\mathbb Z)=O(1/r)$. By equidistribution of irrational rotations the upper density is at most $2\epsilon$ for every fixed $0<\epsilon<1/2$, by discarding a finite prefix.
\end{proof}

\paragraph{Examples.}
In Table~\ref{tab:counts}, Free and Strict require interior membership with unrestricted and equally spaced sites, respectively. Closed permits zero weights on the grid. Only $\uni$ fixes the target at the original empirical mean. In degree three a later tie of the moment bounds occurs at $r=15870$, $n=48669$, with $L_3=U_3=286557184$. The closed and strict counts there are $48669$ and $48670$.
\begin{table}[htbp]
\centering
\caption{Minimum sample sizes for one through fifteen deletions.}\label{tab:counts}
\small
\begin{tabular}{r rrrr rrrr}
\toprule
&\multicolumn{4}{c}{Degree two}&\multicolumn{4}{c}{Degree three}\\
\cmidrule(lr){2-5}\cmidrule(lr){6-9}
$r$&Free&Strict&Closed&$\uni$&Free&Strict&Closed&$\uni$\\
\midrule
1 & 5 & 5 & 4 & 6 & 6 & 6 & 5 & 8\\
2 & 7 & 7 & 7 & 9 & 9 & 9 & 9 & 12\\
3 & 9 & 10 & 9 & 12 & 12 & 12 & 12 & 17\\
4 & 11 & 12 & 12 & 15 & 15 & 15 & 15 & 22\\
5 & 13 & 14 & 14 & 18 & 18 & 18 & 18 & 27\\
6 & 15 & 17 & 17 & 21 & 21 & 21 & 21 & 31\\
7 & 17 & 19 & 19 & 24 & 24 & 24 & 24 & 36\\
8 & 19 & 22 & 21 & 27 & 27 & 27 & 27 & 41\\
9 & 21 & 24 & 24 & 30 & 30 & 30 & 30 & 45\\
10 & 23 & 26 & 26 & 33 & 33 & 33 & 33 & 50\\
11 & 25 & 29 & 29 & 36 & 36 & 36 & 36 & 55\\
12 & 27 & 31 & 31 & 39 & 39 & 39 & 39 & 60\\
13 & 29 & 34 & 34 & 42 & 42 & 43 & 43 & 64\\
14 & 31 & 36 & 36 & 45 & 45 & 46 & 46 & 69\\
15 & 33 & 38 & 38 & 48 & 48 & 49 & 49 & 74\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Testing the projection for one deletion.}
For $n\ge m+2$ and a deletion at $i$, the correction in Proposition~\ref{weights} gives
\[
 nw_j=1+\frac{K_{ji}}{1-K_{ii}}\qquad(j\ne i).
\]
Indeed $K_{ii}<1$ since a coordinate vector cannot be a degree-$m$ polynomial on the grid. This formula requires no endpoint bound. All such weights are positive exactly when $K_{ii}-K_{ij}<1$ for every distinct pair. Exact calculations verify this at
\[
 (m,n)=(20,191),\ (40,721),\ (60,1592),\ (80,2806).
\]
In each case at $n-1$ the test fails for $(i,j)=(0,3)$ with zero-based indexing. These comparisons test only the projection construction. They give no lower bound for other choices of weights.

To check the pairs efficiently, use $\sum_{j\ne i} K_{ij}^2=K_{ii}(1-K_{ii})$ from $K^2=K$. If $K_{ii}<1/2$, every off-diagonal entry has absolute value less than $1-K_{ii}$. Only the remaining rows require individual comparisons.

\paragraph{Remaining questions.}
Do analogous rounding and location estimates hold in higher degree? Is the one-deletion lower bound in Theorem~\ref{lag} attained for every $m$? Is $\uni(m,r)\sim m^2/(4\ell_r)$ for fixed $r$? Does the joint upper limit equal the lower limit in Corollary~\ref{joint}? Is the orthogonal test sufficient beyond degree three? If so, the joint upper bound could be studied through the first Hahn zero alone. How often do the strict and closed grid minima differ beyond degree three?

\paragraph{Reproducibility.}
The proofs are analytic. The optional \textit{GridVerify.py} compares the interval formulas with direct enumeration using exact arithmetic on 660 instances (Python 3.12.16, standard library). It also checks both gap criteria (the quadratic square test and the cubic comparison of minima) for $1\le r<60000$. The cubic minimum rule is checked through $r=10000$, and 54,757 positive Hahn prefixes are tested against the Laguerre bound. The program checks the projection and all moment equations in 90 trials (84 distinct combinations of degree, grid size and deletion set) and performs the one-deletion comparisons above. Output is in \textit{GridVerify.log}. 

\paragraph{AI assistance.}
OpenAI ChatGPT (GPT-6.3 Astra) developed the proofs and wrote the manuscript. Review reports from Anthropic Claude Opus 5.6 and Google Gemini 3.1 Pro informed several rounds of revision. Claude Opus 5.6 suggested the fixed-budget Laguerre bound, the quadratic square criterion, the projection construction using Zaremba's bound, and the single-deletion comparisons. The literature comparison is not a claim of priority.

\end{document}